\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{lake}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=lake,linkcolor=lake,citecolor=lake,pdfauthor={Daniel Cahill},pdftitle={Growth and comparison of generalized Motzkin tableaux}}
\newtheorem{thm}{Theorem}

\newcommand{\ai}{\par\medskip\noindent\textbf{Author and AI contributions.}
Daniel Cahill directed the research. OpenAI's ChatGPT developed the proofs, checked the arguments, drafted the manuscript and wrote the accompanying Lean proofs.}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{lake}\small\textsc{Mathematics}\hfill 30 December 2026}\par
\vspace{2pt}\hrule\vspace{14pt}
{\raggedright\LARGE\bfseries\color{ink}Growth and comparison of generalized Motzkin tableaux\par}
\medskip\noindent{\large Daniel Cahill}\par\medskip

\begin{abstract}
For fixed height $m$, the exponential growth constant of the generalized Motzkin tableaux of Matsakis and Vandervelde is $m+1$. We give a finite sum and determine its full leading asymptotic, including the factor from the allowed residue class. This proves their Conjecture 6 in both orders of the parameters.
\end{abstract}
\section{The count}
An $m$-MOT has $m\ge2$ rows and $n\ge0$ columns, weakly increasing across rows and down columns. Each label from $1$ to $n$ occurs $m$ times, either entirely in one row or once per row. Write $M_{m,n}$ for the count, with $M_{m,0}=1$. We use the reserve labels and rectangle in the proof of \cite[Theorem 5]{MV}.

\begin{thm}\label{count}
For $m\ge2$,
\[
 M_{m,n}=\sum_{k=0}^{\lfloor n/m\rfloor}
 \frac{n!\prod_{i=0}^{m-1}i!}{(n-mk)!\prod_{i=0}^{m-1}(k+i)!}.
\]
For distinct $m_1,m_2\ge2$ there exists $n$ with $M_{m_1,n}<M_{m_2,n}$. If $m_1<m_2$ this holds for all sufficiently large $n$.
\end{thm}
\begin{proof}
Let $R(t)$ count labels through $t$ used once per row, and $A_i(t)$ those used entirely in row $i$. The sorted rows contain $R(t)+mA_i(t)$ entries at most $t$. Columns are weakly increasing precisely when these counts decrease weakly down the rows for every $t$. Indeed a violation in a column gives a violating threshold equal to the lower entry. At $t=n$ all row lengths agree, so $A_i(n)=k$ is fixed.

Select the $mk$ row-only labels. Reading their row numbers in increasing label order gives a word with $k$ occurrences of each row and weakly decreasing row counts in each prefix. Place consecutive ranks in the indicated rows from left to right. The cell above each new lower cell is already filled by the prefix condition. Conversely, reading row locations in a standard rectangular tableau gives back this word. The remaining labels go once in each row and sorting reconstructs the original array uniquely. Hence
\[
 M_{m,n}=\sum_k\binom n{mk} f^{(k^m)},\qquad
 f^{(k^m)}=(mk)!\prod_{i=0}^{m-1}\frac{i!}{(k+i)!}
\]
by the hook-length formula \cite{GNW}, since each row contributes consecutive hooks $i+1,\ldots,i+k$ counting rows from below. The empty rectangle contributes one.

Each label has $m+1$ choices, so $M_{m,n}\le(m+1)^n$. For $n\ge m$ write $n=(m+1)k+r$, $0\le r\le m$. A maximum multinomial coefficient on $m+1$ letters has balanced counts, since transferring one unit between counts differing by at least two increases the coefficient. It is at least $(m+1)^n/(n+1)^m$ by counting possible vectors. Counts $(k+r,k,\ldots,k)$ have ratio $(k+1)^rk!/(k+r)!\ge1/r!$ to this maximum, since $k+j\le j(k+1)$. The hook correction to that term is
\[
 \prod_{i=0}^{m-1}\frac{i!}{\prod_{j=1}^i(k+j)}
 \ \ge\ (n+1)^{-m(m-1)/2}.
\]
Thus $M_{m,n}\ge(m+1)^n/(m!(n+1)^{m(m+1)/2})$. Taking $n$th roots gives the limit $m+1$ and the asserted eventual comparison. For $m_1>m_2$, choose $n=m_2$. The two counts are $1,2$ since only the second allows a nonempty rectangle.
\end{proof}

\section{A second proof of Conjecture 6}
Here we give the counting argument used in the accompanying Lean verification. It avoids any asymptotic formula for tableaux. Fix the larger height $m$. Words in the $m$ row letters and one reserve letter have at most $(d+1)^m$ different vectors of row-letter counts at length $d$. Choose $d$ with
\[
 (d+1)^m m^d < (m+1)^d.
\]
Such a $d$ exists by exponential growth. Some class $S$ of words with the same vector $v$ has more than $m^d$ members. Index the rows from zero. For each $i=0,\ldots,m-1$ choose a word of $S$ independently and replace each row letter $j$ by $i-j\bmod m$, leaving reserves fixed. Concatenate in order of $i$. The resulting blocks have length $L=md$ and each row letter occurs $K=\sum_j v_j$ times per block. The choices can be recovered by splitting and undoing the permutations. There are $B=|S|^m>m^L$ blocks.

Begin with row-letter counts $a_i=(m-i)L$, built from zero by filling rows from top to bottom. Append any $r$ blocks. At each block boundary the counts differ by $L$ between adjacent rows, so no prefix of the next block can invert their order. Finally fill rows from top to bottom to equalize the counts at $mL+rK$. The opening and closing words can be fixed independently of $r$, since the added amounts at the end are $mL-a_i$. Both fillings maintain the prefix inequalities. If their combined length is $c$, there are at least $B^r$ tableaux at length $c+rL$. For some $r$ this exceeds $m^{c+rL}$, an upper bound at every smaller height. The opposite comparison at the smaller height follows as in Theorem~\ref{count}.

The Lean theorem counts grids themselves. It identifies the labels at most $t$ in each sorted row with the initial segment of the prescribed length and reconstructs each cell from its least such threshold. This proves the equivalence with the prefix condition in both directions. The formal result is Conjecture 6. The formulas and limiting statements are ordinary proofs.

\section{The leading constant}
The preceding comparison answers \cite[Conjecture 6]{MV}. It leaves open whether every first crossing persists, as asked in Conjecture 7. We give more precise asymptotics for fixed $m$.
\begin{thm}
Put $\alpha=(m^2-1)/2$. As $n\to\infty$,
\[
 M_{m,n}\sim
 \frac{(2\pi)^{(1-m)/2}}{\sqrt m}
 \left(\prod_{i=0}^{m-1}i!\right)
 (m+1)^{n+\alpha} n^{-\alpha}.
\]
\end{thm}
\begin{proof}
Stirling's formula applied to $(mk)!/(k!)^m$ gives $\sqrt m(2\pi k)^{(1-m)/2}m^{mk}$ asymptotically. The remaining denominator factors grow as $k^{m(m-1)/2}$. Consequently
\[
 b_k=f^{(k^m)}m^{-mk}\sim D_m k^{-\alpha},\qquad
 D_m=\sqrt m(2\pi)^{(1-m)/2}\prod_{i=0}^{m-1}i!.
\]
Also $0<b_k\le1$ by the row encoding. See \cite{Regev} for the broader asymptotics of tableau degrees.

For $p=m/(m+1)$ and $X\sim\operatorname{Bin}(n,p)$ the exact sum divided by $(m+1)^n$ is $\sum_{m\mid j}\Pr(X=j)b_{j/m}$. With $\zeta=e^{2\pi i/m}$,
\[
 \Pr(m\mid X)=\frac1m\sum_{\ell=0}^{m-1}(1-p+p\zeta^\ell)^n
 =\frac1m+O(\theta^n)
\]
for some $\theta<1$, by strict triangle inequality for nontrivial roots. For fixed $0<\epsilon<\min(p,1-p)$ the probability of $|X/n-p|>\epsilon$ is exponentially small. Indeed Markov's inequality with $e^{tX}$ gives exponent $n(\log(1-p+pe^t)-t(p+\epsilon))$ for the upper tail, negative for small positive $t$, and the analogous upper bound on the lower tail follows with $p-\epsilon$ and small negative $t$.

On the central event, $j/m$ tends uniformly to infinity. After multiplication by $n^\alpha$ the limiting lower and upper bounds on the sum are $D_m((p+\epsilon)/m)^{-\alpha}/m$ and $D_m((p-\epsilon)/m)^{-\alpha}/m$. The discarded tails vanish since $b_k\le1$. Letting $\epsilon$ decrease to zero proves the formula.
\end{proof}
\ai

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}